\documentclass[11pt,reqno]{amsart}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{microtype}
\usepackage{array,booktabs,enumitem,tikz,xcolor}
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Realizing every order of the distances between two sets of n points in dimension n-1},
  pdfauthor={Brandon Barker}}

\setlist{itemsep=0.2em,topsep=0.3em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,\,#2\rangle}
\newcommand{\T}{^{\mathsf{T}}}
\newcommand{\Ip}{I_{+}}
\newcommand{\Ineg}{I_{-}}
\newcommand{\cp}{c_{+}}
\newcommand{\cm}{c_{-}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\step}[1]{\emph{#1.}\enspace}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\begin{document}

\title[Distance orders between two sets of points]{Realizing every order of the distances\\ between two sets of $n$ points in dimension $n-1$}
\author{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}
\thanks{The results, proofs and text of this paper were produced by AI systems. See the statement on formalization and methodology at the end of the paper.}

\begin{abstract}
Let $R(G)$ be the least dimension $d$ such that every strict total order on the edges of a graph $G$ is the order of the edge lengths of some injective placement of its vertices in $\mathbb{R}^d$. For the complete bipartite graph $K_{n,n}$, Almendra-Hern\'andez and Mart\'inez-Sandoval proved that $n-1\le R(K_{n,n})\le n$, and Maldonado, Raggi and Rold\'an-Pensado conjectured that $R(K_{n,n})=n-1$. A preprint posted on Diderot in November 2026 proved this conjecture for every $n\ge 2$. We give a different proof of the same theorem. The $2n$ points realizing a given order in $\mathbb{R}^{n-1}$ can be chosen so that no $n$ of them lie on a common hyperplane and all distances among them are distinct. For $n\ge 4$ we start from a configuration in which all distances between the two vertex classes are equal, with one class on a sphere and the other at two antipodal points of the orthogonal axis, and we move the points slightly so that the first-order changes of the squared distances follow the prescribed order. Such a motion exists whenever some real matrix whose entries follow the order, or the transpose of such a matrix, admits nonzero row weights with zero sum, at least two of each sign, for which the weighted column sums take at most two values. We find such a matrix for every order when $n=4$ by a finite case analysis, and for larger $n$ by induction. The proof has been formalized in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

Let $G=(V,E)$ be a finite graph. An injective map $\varphi\colon V\to\R^d$ for which the lengths $\norm{\varphi(u)-\varphi(v)}$ of the edges $uv\in E$ are pairwise distinct induces a strict total order $\prec$ on $E$ by the rule
\begin{equation*}
uv\prec xy \iff \norm{\varphi(u)-\varphi(v)}<\norm{\varphi(x)-\varphi(y)}\,.
\end{equation*}
A strict total order on $E$ is \emph{realizable} in $\R^d$ if some such map induces it. Following Maldonado, Mart\'inez-Sandoval, Raggi and Rold\'an-Pensado~\cite[Section~1.1]{MMRR}, we write
\begin{equation*}
R(G)=\min\{d : \text{every strict total order on } E \text{ is realizable in } \R^d\}\,.
\end{equation*}
In this paper we give a formally verified proof that $R(K_{n,n})=n-1$ for the complete bipartite graph with $n$ vertices in each class.

\subsection{Background and previous results}

The question of which orders of pairwise distances occur in a given Euclidean dimension has been studied in several fields, surveyed in~\cite[Section~1.1]{MMRR}. According to that survey, Shepard~\cite{She62} considered it in nonmetric multidimensional scaling, and in ordinal embedding one tries to recover a point configuration from comparisons of distances~\cite{AC17}. Bilu and Linial studied it for monotone embeddings of finite metric spaces. Their parameter $d(n,\ell_2)$ coincides with $R(K_n)$~\cite[Section~1.1]{MMRR}, and they proved $\lfloor n/2\rfloor\le R(K_n)\le n$~\cite[Lemma~3]{BL05}. For $n\ge 3$ the upper bound $R(K_n)\le n-2$ holds. It goes back to a theorem of Guttman~\cite{Gut68}, for which Lingoes~\cite{Lin71} gave a spectral proof (see~\cite[Section~1.1]{MMRR}), and Almendra-Hern\'andez and Mart\'inez-Sandoval proved it again~\cite[Proposition~9]{AM22}. Whether $R(K_n)=n-2$ for every $n\ge 7$ was asked in~\cite[Problem~6.3]{MMRR}. A preprint by Talia~\cite{Tal26b} answers this in the affirmative with a spectral criterion, using exact computer checks for $n\le 128$.

Almendra-Hern\'andez and Mart\'inez-Sandoval introduced the bipartite version of the problem. For $2\le n\le m$ they proved $n-1\le R(K_{n,m})\le n$~\cite[Theorem~2]{AM22} and asked which of the two values is correct~\cite[Problem~1]{AM22}. For $n\ge 3$ the lower bound comes from a cyclic order on the edges of $K_{n,n}$ that is not realizable in $\R^{n-2}$~\cite[Proposition~10]{AM22}. For the upper bound they place the smaller class at the vertices of a regular simplex in $\R^n$ and choose the points of the other class so that all edge lengths are close to $1$~\cite[Proposition~13 and Corollary~14]{AM22}. They observed that their argument for the complete graph, which treats the shortest edge separately, does not carry over directly to the bipartite case, because it offers no way to compare the shortest edges at different points of the second class~\cite[Section~6]{AM22}.

Maldonado, Raggi and Rold\'an-Pensado constructed an order on the edges of $K_{n,n+1}$ that is not realizable in $\R^{n-1}$~\cite[Theorem~2]{MRR}, which gives $R(K_{n,m})=n$ for $2\le n<m$. For equal sizes they reported that an exhaustive computer analysis shows $R(K_{n,n})\le n-1$ for $n\le 3$~\cite[Section~1]{MRR}, and for $n=3$ they constructed a realization of each of the $9!$ orders~\cite[Section~5]{MRR}. They also found by numerical optimization a realization in $\R^3$ for each of $10{,}000$ random orders on the edges of $K_{4,4}$, and on this evidence conjectured that every order on the edges of $K_{d+1,d+1}$ is realizable in $\R^d$~\cite[Section~5]{MRR}. The question was posed again for $n\ge 4$ in~\cite[Problem~6.4]{MMRR}. In November 2026 a preprint by Talia~\cite{Tal26a}, produced by AI agents, proved that $R(K_{n,n})=n-1$ for every $n\ge 2$. In December 2026 Wu and Peng gave a sufficient condition for realizability in $\R^3$ that holds for at least $98.878\%$ of the orders on the edges of $K_{4,4}$~\cite[Theorem~1]{WP26}.

\subsection{Main results}

Our first result is the statement conjectured in~\cite[Section~5]{MRR}, which answers~\cite[Problem~6.4]{MMRR} and was first proved in~\cite{Tal26a}. We give a different proof, formalized in Lean.

\begin{theorem}[{\cite{Tal26a}}]\label{thm:main}
For every integer $n\ge 2$ we have $R(K_{n,n})=n-1$.
\end{theorem}

The inequality $R(K_{n,n})\ge n-1$ is due to Almendra-Hern\'andez and Mart\'inez-Sandoval~\cite[Theorem~2]{AM22}, and the inequality $R(K_{n,n})\le n-1$ for $n\le 3$ was known from~\cite[Section~1]{MRR}. The upper bound for $n\ge 4$ was first proved in~\cite{Tal26a}. Together with~\cite[Theorem~2]{MRR}, Theorem~\ref{thm:main} determines $R(K_{n,m})$ for all $n,m\ge 2$. The hypothesis $n\ge 2$ cannot be dropped, since two distinct points require positive dimension and so $R(K_{1,1})=1$.

Throughout, $[n]=\{1,\dots,n\}$. We identify the edges of $K_{n,n}$ with the pairs $(i,j)\in[n]\times[n]$ and write $p_i$ and $q_j$ for the images of the vertices in the two classes. By an \emph{order} on $[n]\times[n]$ we always mean a strict total order. A finite indexed family of points in $\R^d$ is in \emph{general position} if no $d+1$ of its members, taken at distinct indices, lie on a common affine hyperplane. Equivalently, every $d+1$ members are affinely independent.

The definition of realizability in~\cite[Section~1]{MRR} requires general position. The following theorem, which contains the upper bound in Theorem~\ref{thm:main}, meets this requirement. General position and distinct distances among all the points are obtained in~\cite[Section~1]{Tal26a} by a generic perturbation.

\begin{theorem}\label{thm:upper}
Let $d\ge 1$ and let $\prec$ be an order on $[d+1]\times[d+1]$. There exist points $p_1,\dots,p_{d+1}$ and $q_1,\dots,q_{d+1}$ in $\R^d$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item the family of all $2d+2$ points is in general position, and for all $i,j,k,l\in[d+1]$ we have $\norm{p_i-q_j}<\norm{p_k-q_l}$ if and only if $(i,j)\prec(k,l)$,
\item the distances $\norm{x-y}$, as $\{x,y\}$ ranges over the unordered pairs of distinct members of this family, are pairwise distinct.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:conventions}
In~\cite[Section~1]{MRR} the two sets of points are required to be in general position, and the term is explained for a single set. Condition~(a) imposes general position on the union, which implies it for each set separately. Since $\prec$ is a strict total order, (a) also implies that the distances $\norm{p_i-q_j}$ are pairwise distinct. Condition~(b) is the stronger requirement stated in the abstract of~\cite{MRR}. In~\cite[Section~1]{AM22} repeated points within each class are allowed. The value in Theorem~\ref{thm:main} is the same under their convention, because our realizations have distinct points and the lower bound in Section~\ref{sec:lower} holds without this assumption. For total preorders, which allow ties, the least dimension is $n$~\cite[Theorem~2]{AM22}.
\end{remark}

\subsection{Outline of the proof}

We record an order on $[n]\times[n]$ by a real $n\times n$ matrix $M$ with distinct entries, and we may replace $M$ by any other matrix whose entries are in the same order. Our constructions for $n\ge 3$ begin with points $P_i$ and $Q_j$ for which the squared distances $\norm{P_i-Q_j}^2$ are equal. If there are vectors $P_i'$ and $Q_j'$ with $\ip{P_i-Q_j}{P_i'-Q_j'}=M_{ij}$ for all $i,j$, then for small $\varepsilon>0$ the points $P_i+\varepsilon P_i'$ and $Q_j+\varepsilon Q_j'$ realize the order of $M$ (Lemma~\ref{lem:first}).

For $n\ge 4$ we put the points $P_i$ on a sphere centered at the origin in a hyperplane of $\R^{n-1}$ and each $Q_j$ at one of two antipodal points $\pm f$ on the axis orthogonal to that hyperplane. The $n$ points $P_i$ lie in a space of dimension $n-2$ and therefore satisfy an affine dependence $\sum_i\lambda_iP_i=0$ with $\sum_i\lambda_i=0$. Summing the prescribed first-order changes against $\lambda$ cancels the contribution of $Q_j'$, and what remains depends on $j$ only through the choice between $f$ and $-f$. Hence the weighted column sums $\sum_i\lambda_iM_{ij}$ can take at most two values. In Section~\ref{sec:construction} we show that this condition is also sufficient, provided that all $\lambda_i$ are nonzero and at least two have each sign. The points with $\lambda_i>0$ and those with $\lambda_i<0$ are then the vertices of two simplices in orthogonal subspaces with a common weighted centroid.

It remains to find for each order a matrix representing it such that the matrix or its transpose admits such weights. In Section~\ref{sec:induction} we pass from size $n$ to size $n+1$. We delete the row and the column containing the smallest entry and apply the hypothesis to the rest. We then give the deleted row a small weight, adjust one other weight and the entries of one other row, and solve for the smallest entry. With the sign of the small weight chosen suitably, the solution tends to $-\infty$ as the weight tends to zero, so the smallest entry stays smallest. In Section~\ref{sec:four} we treat $n=4$. There the weights are the coefficients of the affine dependence among four points of the plane formed from differences of columns. It suffices to examine a few of the largest and smallest entries of the order. Up to symmetry, thirteen integer matrices cover all cases.

The cases $n=2$ and $n=3$ are treated in Section~\ref{sec:small}, the first by three explicit configurations on the line and the second by two planar constructions and a finite search. In Section~\ref{sec:perturb} a further small motion towards points of the moment curve gives general position and distinct distances. In Section~\ref{sec:lower} we reprove the lower bound with the cyclic order of~\cite[Proposition~10]{AM22}, using an affine dependence among the points $q_j$ in place of Helly's theorem. A third proof for the same order, through the affine span of differences of squared distances, is given in~\cite[Section~4]{Tal26a}.

\subsection{Related methods}

Realizing an order by small deviations from equal distances is a familiar device, used for instance for the upper bound $R(K_{n,m})\le n$ in~\cite[Proposition~13]{AM22}. As described in~\cite[Remark~4.2]{MMRR}, the construction of Avdiukhin, Chatziafratis, Fischer and Yaroslavtsev~\cite[Theorem~9]{ACFY} fixes the squared norms of all points and sets the inner products along the edges according to their ranks, which yields $R(G)\le 4a(G)$, where $a(G)$ is the arboricity of $G$. Wu and Peng~\cite[Section~2]{WP26} point out that first-order expansions about configurations with equal distances also occur in de Leeuw's analysis of nonmetric unfolding~\cite[Section~3]{dL83}.

The earlier proof of Theorem~\ref{thm:main} in~\cite{Tal26a} also starts from equal distances and allows either orientation of the matrix. There the points of one class lie on the unit sphere and those of the other at its center. This works when some matrix representing the order has row weights $\beta_i$ with $\sum_i\beta_i=1$ and $2\max_i|\beta_i|<\sum_i|\beta_i|$ for which the weighted column sums are constant~\cite[Section~1]{Tal26a}. The argument of~\cite[Sections~2 and~3]{Tal26a} shows by contradiction, uniformly for $n\ge 3$, that such a matrix exists in one of the two orientations: otherwise one fixed row and one fixed column would each be dominated by the other rows and columns throughout the cone of matrices representing the order, which is impossible. Our construction uses weights of sum zero and allows two values of the weighted column sums, and we obtain the weights explicitly by a case analysis for $n=4$ and an induction. The criterion of~\cite{Tal26a} for $n=3$ is the one used in Lemma~\ref{lem:triangle}.

The construction of Wu and Peng~\cite[Proposition~3]{WP26} for $K_{4,4}$ is close to ours in the case $n=4$. They also prescribe first-order changes of squared distances in a configuration with four points on a circle and two poles, and they also obtain points in general position with distinct distances~\cite[Theorem~1]{WP26}. Their criterion splits the order into short and long edges and requires that four planar points, formed from the differences within two disjoint pairs of rows of the resulting binary matrix, be in strictly convex position. This corresponds to condition~(i) of Lemma~\ref{lem:tests} for disjoint pairs and a binary matrix. To cover all orders for $n=4$, our proof also uses overlapping pairs, a second condition for degenerate configurations, and matrices with three values. The induction of Section~\ref{sec:induction} extends the result to every $n$. If one prescribes only a division of the edges into short and long ones, every such division of the edges of $K_{4,4}$ is realizable in the plane by a theorem of Angelini et al.~\cite[Theorem~3]{Ang25}.

\section{Preliminaries}\label{sec:prelim}

In this section we fix notation for matrices and state the perturbation lemma used in all constructions for $n\ge 3$. We write $\ip{x}{y}$ for the Euclidean inner product and $\norm{x}$ for the Euclidean norm.

A real $n\times n$ matrix $M$ with pairwise distinct entries \emph{represents} the order $\prec$ on $[n]\times[n]$ if $M_{ij}<M_{kl}$ exactly when $(i,j)\prec(k,l)$. Every order is represented by the matrix of its ranks. Two matrices \emph{have the same order} if they represent the same order. A matrix $W$ is \emph{weakly increasing} along the order of $M$ if $M_{ij}<M_{kl}$ implies $W_{ij}\le W_{kl}$.

We say that a matrix $M$ with distinct entries is \emph{realizable} in $\R^d$ if there are points $p_i,q_j\in\R^d$, not necessarily distinct, such that $\norm{p_i-q_j}<\norm{p_k-q_l}$ if and only if $M_{ij}<M_{kl}$. This depends only on the order of $M$. Interchanging the two families shows that $M$ is realizable in $\R^d$ if and only if its transpose $M\T$ is, and realizability is also invariant under permutations of rows and of columns.

\begin{lemma}\label{lem:first}
Let $E$ be a Euclidean space of dimension $d$ and let $M$ be an $n\times n$ matrix with distinct entries. Suppose that there are vectors $P_i,P_i',Q_j,Q_j'\in E$ and a number $\kappa$ such that for all $i,j\in[n]$
\begin{equation*}
\norm{P_i-Q_j}^2=\kappa \qquad\text{and}\qquad \ip{P_i-Q_j}{P_i'-Q_j'}=M_{ij}\,.
\end{equation*}
Then $M$ is realizable in $\R^d$.
\end{lemma}

\begin{proof}
For $\varepsilon>0$ let $p_i=P_i+\varepsilon P_i'$ and $q_j=Q_j+\varepsilon Q_j'$. Then
\begin{equation*}
\norm{p_i-q_j}^2=\kappa+2\varepsilon M_{ij}+\varepsilon^2\norm{P_i'-Q_j'}^2\,.
\end{equation*}
If $M_{ij}<M_{kl}$, the difference $\norm{p_k-q_l}^2-\norm{p_i-q_j}^2$ equals $\varepsilon\bigl(2(M_{kl}-M_{ij})+\varepsilon\beta\bigr)$ for a number $\beta$ independent of $\varepsilon$, and is therefore positive for all sufficiently small $\varepsilon>0$. Since there are finitely many pairs of entries, one $\varepsilon>0$ works for all of them. As the entries of $M$ are distinct, the distances then have the same order as $M$. A linear isometry from $E$ onto $\R^d$ completes the proof.
\end{proof}

\section{The construction in dimension \texorpdfstring{$n-1$}{n-1}}\label{sec:construction}

We now describe the linear condition on a matrix under which Lemma~\ref{lem:first} applies in dimension $n-1$.

\begin{definition}\label{def:weighting}
A \emph{two-level weighting} of a real $n\times n$ matrix $M$ consists of weights $\lambda_1,\dots,\lambda_n\in\R$, signs $\omega_1,\dots,\omega_n\in\{1,-1\}$ and two real numbers $\cp,\cm$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\sum_i\lambda_i=0$ and $\lambda_i\ne 0$ for all $i$,
\item at least two of the $\lambda_i$ are positive and at least two are negative,
\item for every $j$, the sum $\sum_i\lambda_iM_{ij}$ equals $\cp$ if $\omega_j=1$ and $\cm$ if $\omega_j=-1$.
\end{enumerate}
An order on $[n]\times[n]$ is \emph{weightable} if some matrix $N$ representing it has the property that $N$ or $N\T$ has a two-level weighting.
\end{definition}

The numbers $\cp$ and $\cm$ may coincide, and all signs $\omega_j$ may be equal. Condition~(ii) forces $n\ge 4$. Weightability is invariant under transposition and under permutations of rows and columns.

To see where condition~(iii) comes from, consider points $P_i$ in the hyperplane orthogonal to a unit vector $f$ and points $Q_j=\omega_jf$. If $\sum_i\lambda_i=0$ and $\sum_i\lambda_iP_i=0$, then for any vectors $P_i'$ and $Q_j'$
\begin{equation*}
\sum_i\lambda_i\ip{P_i-Q_j}{P_i'-Q_j'}=\sum_i\lambda_i\ip{P_i}{P_i'}-\omega_j\sum_i\lambda_i\ip{f}{P_i'}\,,
\end{equation*}
because $\sum_i\lambda_i(P_i-Q_j)=0$. The right-hand side depends on $j$ only through $\omega_j$. The next proposition is a converse.

\begin{proposition}\label{prop:construction}
If an $n\times n$ matrix $M$ with distinct entries has a two-level weighting, then $M$ is realizable in $\R^{n-1}$.
\end{proposition}

\begin{proof}
Let $\Ip=\{i:\lambda_i>0\}$ and $\Ineg=\{i:\lambda_i<0\}$, and write $n_\pm=|I_\pm|\ge 2$. Dividing $\lambda$, $\cp$ and $\cm$ by $\sum_{i\in\Ip}\lambda_i$, we may assume that $\sum_{i\in\Ip}\lambda_i=1$ and hence $\sum_{i\in\Ineg}\lambda_i=-1$. Let $\tau_i=|\lambda_i|$.

\step{Step 1 (Two simplices in orthogonal subspaces)}
Let $e_1,\dots,e_n$ be the standard basis of $\R^n$. For each choice of sign $\pm$ and each $i\in I_\pm$ put
\begin{equation*}
s_\pm=\sum_{k\in I_\pm}\sqrt{\tau_k}\,e_k\,,\qquad a_i=\frac{e_i}{\sqrt{\tau_i}}-s_\pm\,.
\end{equation*}
The vectors $s_+$ and $s_-$ are orthogonal unit vectors, and every $a_i$ is orthogonal to both. If $i$ and $k$ lie in the same set $I_\pm$, then
\begin{equation}\label{eq:gram}
\ip{a_i}{a_k}=\frac{\delta_{ik}}{\tau_i}-1\,,\qquad \sum_{k\in I_\pm}\tau_ka_k=0\,,
\end{equation}
where $\delta_{ik}$ is the Kronecker symbol, and $\ip{a_i}{a_k}=0$ otherwise. Consequently, for any coefficients $b_k$ and any $i\in I_\pm$,
\begin{equation}\label{eq:comb}
\Bigl\langle a_i,\sum_{k=1}^n b_ka_k\Bigr\rangle=\frac{b_i}{\tau_i}-\sum_{k\in I_\pm}b_k\,.
\end{equation}
Let $E\subset\R^n$ be the orthogonal complement of $s_+-s_-$, which has dimension $n-1$, and let $f=(s_++s_-)/\sqrt2$. Then $E$ contains $f$ and all $a_i$, and $f$ is a unit vector orthogonal to all $a_i$.

\step{Step 2 (Points on a common sphere)}
Let $\theta_+=1$ and $\theta_-=\sqrt{(n_+-1)/(n_--1)}$, so that $\theta_\pm^2(n_\pm-1)=n_+-1$. For $i\in I_\pm$ put $u_i=\theta_\pm a_i$, and define
\begin{equation*}
z=\sum_{\pm}\frac{\theta_\pm}{2}\sum_{k\in I_\pm}(1-n_\pm\tau_k)\,a_k\,.
\end{equation*}
Since $\sum_{k\in I_\pm}(1-n_\pm\tau_k)=0$, equation~\eqref{eq:comb} gives $2\ip{u_i}{z}=\theta_\pm^2(1/\tau_i-n_\pm)$ for $i\in I_\pm$. By~\eqref{eq:gram} we obtain
\begin{equation*}
\norm{u_i}^2-2\ip{u_i}{z}=\theta_\pm^2\Bigl(\frac1{\tau_i}-1\Bigr)-\theta_\pm^2\Bigl(\frac1{\tau_i}-n_\pm\Bigr)=n_+-1\,.
\end{equation*}
Hence all points $P_i=u_i-z$ have the same squared norm $r^2=n_+-1+\norm{z}^2>0$. We put $Q_j=\omega_jf$. As $P_i$ is orthogonal to $f$, we have $\norm{P_i-Q_j}^2=r^2+1$ for all $i,j$.

\step{Step 3 (The displacements)}
Let $\alpha^\pm_i=c_\pm$ for $i\in\Ip$ and $\alpha^\pm_i=0$ for $i\in\Ineg$, so that $\sum_i\lambda_i\alpha^\pm_i=c_\pm$. Put $\rho_i=(\alpha^+_i+\alpha^-_i)/2$ and $\xi_i=(\alpha^-_i-\alpha^+_i)/2$. Then $\rho_i-\omega_j\xi_i$ equals $\alpha^+_i$ if $\omega_j=1$ and $\alpha^-_i$ if $\omega_j=-1$. For a fixed column $j$, the numbers $y_i=\rho_i-\omega_j\xi_i-M_{ij}$ therefore satisfy $\sum_i\lambda_iy_i=0$, that is,
\begin{equation*}
\gamma_j:=\sum_{i\in\Ip}\tau_iy_i=\sum_{i\in\Ineg}\tau_iy_i\,.
\end{equation*}
Define
\begin{equation*}
H_j=\sum_{\pm}\frac1{\theta_\pm}\sum_{k\in I_\pm}\tau_ky_k\,a_k\,,\qquad \sigma_j=-\bigl(\gamma_j+\ip{z}{H_j}\bigr)\,.
\end{equation*}
By~\eqref{eq:comb}, $\ip{u_i}{H_j}=y_i-\gamma_j$ for every $i$, and so $\ip{P_i}{H_j}-\sigma_j=y_i$. Now let
\begin{equation*}
P_i'=\frac{\rho_i}{r^2}P_i+\xi_if\,,\qquad Q_j'=H_j+\omega_j\sigma_jf\,.
\end{equation*}
Since $P_i$ and $H_j$ are orthogonal to $f$,
\begin{equation*}
\ip{P_i-Q_j}{P_i'-Q_j'}=\rho_i-\omega_j\xi_i-\ip{P_i}{H_j}+\sigma_j=\rho_i-\omega_j\xi_i-y_i=M_{ij}\,.
\end{equation*}
All these vectors lie in $E$, and Lemma~\ref{lem:first} with $\kappa=r^2+1$ completes the proof.
\end{proof}

In this configuration $\sum_{i\in I_\pm}\tau_iP_i=-z$ for both signs, so $\sum_i\lambda_iP_i=0$ and the weights form the affine dependence discussed before Proposition~\ref{prop:construction}. Figure~\ref{fig:config} shows the case $n=4$ with equal $|\lambda_i|$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x={(-0.9cm,-0.55cm)},y={(2.2cm,0cm)},z={(0cm,1.7cm)},font=\small]
\draw[gray] plot[domain=0:360,samples=120,smooth cycle,variable=\t] ({cos(\t)},{sin(\t)},0);
\draw[gray,dashed] (0,0,-1.25)--(0,0,1.25);
\foreach \x/\y in {1/0,-1/0,0/1,0/-1} \draw[gray!60] (0,0,1)--(\x,\y,0)--(0,0,-1);
\draw[thick] (-1,0,0)--(1,0,0);
\draw[thick,linkblue] (0,-1,0)--(0,1,0);
\foreach \x/\y in {1/0,-1/0} \fill (\x,\y,0) circle (2.2pt);
\foreach \x/\y in {0/1,0/-1} \fill[linkblue] (\x,\y,0) circle (2.2pt);
\foreach \h in {1,-1} \draw[fill=white,thick] (0,0,\h) circle (2.6pt);
\node[below left=-1pt,fill=white,inner sep=1pt] at (1,0,0) {$P_1$};
\node[above right=-1pt,fill=white,inner sep=1pt] at (-1,0,0) {$P_2$};
\node[right=2pt] at (0,1,0) {$P_3$};
\node[left=2pt] at (0,-1,0) {$P_4$};
\node[right=5pt] at (0,0,1.05) {$f$};
\node[right=5pt] at (0,0,-1.05) {$-f$};
\end{tikzpicture}
\caption{The initial configuration in $\R^3$ for $n=4$ and $\lambda=\tfrac12(1,1,-1,-1)$. The segments $P_1P_2$ and $P_3P_4$ are orthogonal diameters of a circle, each $Q_j$ lies at $f$ or at $-f$, and all distances $\norm{P_i-Q_j}$ are equal.}
\label{fig:config}
\end{figure}

\section{The induction step}\label{sec:induction}

In this section we extend weightability from size $n$ to size $n+1$. The idea is to set aside the row and the column that contain the smallest entry. The entry in their intersection must only be smaller than all others, and this freedom allows us to restore the weighted sum in the new column after giving the new row a small weight.

\begin{proposition}\label{prop:step}
If every order on $[n]\times[n]$ is weightable, then every order on $[n+1]\times[n+1]$ is weightable.
\end{proposition}

\begin{proof}
Let $M$ be an $(n+1)\times(n+1)$ matrix with distinct entries and let $(a,b)$ be the position of its smallest entry. We write $I=[n+1]\setminus\{a\}$ and $J=[n+1]\setminus\{b\}$ and call the entries indexed by $I\times J$ the \emph{old} entries. By hypothesis there is a matrix $N=(N_{ij})_{(i,j)\in I\times J}$ with the same order as the old entries of $M$ such that $N$ or $N\T$ has a two-level weighting. Since weightability is invariant under transposition, we may assume that $N$ itself has a two-level weighting $(\lambda,\omega,\cp,\cm)$.

\step{Step 1 (Extending $N$)}
The map sending $M_{ij}$ to $N_{ij}$ for $(i,j)\in I\times J$ is strictly increasing on a finite subset of $\R$ and therefore extends to a strictly increasing map $\R\to\R$. Let $A_j$ for $j\in J$ and $B_i$ for $i\in I$ be the images of $M_{aj}$ and $M_{ib}$ under such an extension. Then the numbers $N_{ij}$, $A_j$ and $B_i$ together have the same order as the entries of $M$ other than $M_{ab}$.

Choose distinct $i_0,i_1\in I$ with $\lambda_{i_0}>0$ and $\lambda_{i_1}>0$, and put $v=\cp-\sum_{i\in I}\lambda_iB_i$. If $v=0$, we change $B_{i_0}$ by a nonzero amount small enough to preserve the order, after which $v\ne 0$.

\step{Step 2 (The new matrix and weights)}
For $\eta>0$ let $\delta=-v\eta$. We define new weights by
\begin{equation*}
\tilde\lambda_a=\delta\,,\qquad \tilde\lambda_{i_1}=\lambda_{i_1}-\delta\,,\qquad \tilde\lambda_i=\lambda_i\quad\text{for } i\in I\setminus\{i_1\}\,,
\end{equation*}
and an $(n+1)\times(n+1)$ matrix $\tilde N$ by
\begin{align*}
\tilde N_{i_0j}&=N_{i_0j}-\frac{\delta}{\lambda_{i_0}}(A_j-N_{i_1j})\,, & \tilde N_{ij}&=N_{ij}\quad\text{for } i\in I\setminus\{i_0\}\,,\\
\tilde N_{aj}&=A_j\,, & \tilde N_{ib}&=B_i\,,
\end{align*}
where $j\in J$ and $i\in I$, together with
\begin{equation*}
\tilde N_{ab}=\frac1\delta\Bigl(\cp-\sum_{i\in I}\tilde\lambda_iB_i\Bigr)=\frac v\delta+B_{i_1}=-\frac1\eta+B_{i_1}\,.
\end{equation*}
Column $b$ receives the sign $\omega_b=1$, and the other signs and $\cp,\cm$ are kept.

\step{Step 3 (Verification)}
The weights $\tilde\lambda_i$ sum to zero. For $j\in J$, using $i_0\ne i_1$, we get
\begin{equation*}
\sum_{i=1}^{n+1}\tilde\lambda_i\tilde N_{ij}=\sum_{i\in I}\lambda_iN_{ij}-\delta N_{i_1j}-\delta(A_j-N_{i_1j})+\delta A_j=\sum_{i\in I}\lambda_iN_{ij}\,,
\end{equation*}
and for column $b$ the sum equals $\cp$ by the choice of $\tilde N_{ab}$. As $\eta\to 0$, the weights $\tilde\lambda_i$ for $i\in I$ tend to $\lambda_i$ and keep their signs, while $\tilde\lambda_a\ne 0$. The entries of $\tilde N$ other than $\tilde N_{ab}$ tend to the corresponding numbers $N_{ij}$, $A_j$, $B_i$, and $\tilde N_{ab}$ tends to $-\infty$. Hence for all sufficiently small $\eta>0$ the matrix $\tilde N$ has the same order as $M$ and $(\tilde\lambda,\omega,\cp,\cm)$ is a two-level weighting of $\tilde N$.
\end{proof}

\section{The case \texorpdfstring{$n=4$}{n=4}}\label{sec:four}

We now supply the base of the induction.

\begin{proposition}\label{prop:four}
Every order on $[4]\times[4]$ is weightable.
\end{proposition}

\subsection{Weights from column differences}

For $n=4$ condition~(iii) of Definition~\ref{def:weighting} says that the weighted column sums agree within each of two groups of columns. Each equality between two such sums is a linear condition on $\lambda$. Two of these conditions, together with $\sum_i\lambda_i=0$, generically determine $\lambda$ up to a scalar, and $\lambda$ is then the vector of coefficients of the affine dependence among four points in the plane.

For $x,y\in\R^4$ and $i,j,k\in[4]$ let
\begin{equation*}
\Delta_{ijk}(x,y)=(x_j-x_i)(y_k-y_i)-(y_j-y_i)(x_k-x_i)
\end{equation*}
and define
\begin{equation*}
\Lambda(x,y)=\bigl(\Delta_{234}(x,y),\,-\Delta_{134}(x,y),\,\Delta_{124}(x,y),\,-\Delta_{123}(x,y)\bigr)\,.
\end{equation*}
These are the signed $3\times 3$ minors of the $3\times 4$ matrix with rows $(1,1,1,1)$, $x$ and $y$. Expanding the determinant of this matrix with one of its rows repeated, we obtain for $\lambda=\Lambda(x,y)$
\begin{equation*}
\sum_i\lambda_i=0\,,\qquad \sum_i\lambda_ix_i=0\,,\qquad \sum_i\lambda_iy_i=0\,.
\end{equation*}
We say that $\Lambda(x,y)$ is \emph{balanced} if it has two positive and two negative entries. Geometrically this means that the four points $(x_i,y_i)$ are the vertices of a strictly convex quadrilateral, with equal signs at opposite vertices.

An \emph{admissible choice} of column pairs consists of pairs $(a,b)$ and $(c,d)$ of indices in $[4]$ such that $a,b,c,d$ are pairwise distinct, or $b=d$ and $a,b,c$ are pairwise distinct. For a $4\times 4$ matrix $N$ and such a choice we write $x(N)=(N_{ia}-N_{ib})_{i\in[4]}$ and $y(N)=(N_{ic}-N_{id})_{i\in[4]}$.

\begin{lemma}\label{lem:minors}
Let $N$ be a real $4\times 4$ matrix. If $\Lambda(x(N),y(N))$ is balanced for some admissible choice of column pairs, then $N$ has a two-level weighting with weights $\lambda=\Lambda(x(N),y(N))$.
\end{lemma}

\begin{proof}
Write $S_j=\sum_i\lambda_iN_{ij}$. Then $S_a=S_b$ and $S_c=S_d$. If the pairs are disjoint, we set $\omega_a=\omega_b=1$, $\omega_c=\omega_d=-1$, $\cp=S_a$ and $\cm=S_c$. If $b=d$, we set $\omega_a=\omega_b=\omega_c=1$ and $\cp=S_a$, and for the remaining column $e$ we set $\omega_e=-1$ and $\cm=S_e$.
\end{proof}

\subsection{Reduction to integer matrices}

The next lemma allows us to test integer matrices that record only a coarse version of the order. The second alternative handles the degenerate case in which the four points of the integer matrix lie in two coinciding pairs.

\begin{lemma}\label{lem:tests}
Let $M$ be a $4\times 4$ matrix with distinct entries and let $W$ be an integer $4\times 4$ matrix that is weakly increasing along the order of $M$. Suppose that for $W$, or for $W\T$ in place of $W$, there is an admissible choice of column pairs such that one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Lambda(x(W),y(W))$ is balanced,
\item $y(W)=0$, and the four entries of $x(W)$ take exactly two values, each of them twice.
\end{enumerate}
Then the order of $M$ is weightable.
\end{lemma}

\begin{proof}
After transposing both matrices if necessary, we may assume that the hypothesis holds for $W$. Let $r_{ij}\in\{0,\dots,15\}$ be the number of entries of $M$ smaller than $M_{ij}$, and let $N_{ij}=2^{r_{ij}}$. For every $\varepsilon>0$ the matrix $W+\varepsilon N$ has the same order as $M$. By Lemma~\ref{lem:minors} it suffices to show that $\Lambda(x(W+\varepsilon N),y(W+\varepsilon N))$ is balanced for small $\varepsilon>0$.

In case~(i) this follows from continuity. In case~(ii) we have $y(W+\varepsilon N)=\varepsilon\, y(N)$, and since each $\Delta_{ijk}$ is linear in its second argument,
\begin{equation*}
\Lambda\bigl(x(W+\varepsilon N),y(W+\varepsilon N)\bigr)=\varepsilon\,\Lambda\bigl(x(W)+\varepsilon x(N),y(N)\bigr)\,.
\end{equation*}
It is therefore enough that $\Lambda(x,y)$ is balanced for $x=x(W)$ and $y=y(N)$. Suppose first that $x_1=x_2\ne x_3=x_4$, and put $g=x_3-x_1$. A direct computation gives
\begin{equation*}
\Lambda(x,y)=\bigl(g(y_4-y_3),\,-g(y_4-y_3),\,g(y_1-y_2),\,-g(y_1-y_2)\bigr)\,.
\end{equation*}
For each of the other two pairings, $\Lambda(x,y)$ likewise consists of two pairs of opposite entries of the form $\pm g(y_i-y_k)$. It remains to check that the entries $y_i=N_{ic}-N_{id}$ are pairwise distinct. An equality $y_i=y_k$ with $i\ne k$ would give $2^{r_{ic}}+2^{r_{kd}}=2^{r_{kc}}+2^{r_{id}}$ for four distinct exponents. This is impossible, because the sum containing the largest of the four powers exceeds the other sum.
\end{proof}

\subsection{The case analysis}

Two positions in a matrix are \emph{aligned} if they lie in the same row or in the same column. In each case below, the entries of $W$ that are not mentioned are zero, and $W$ is weakly increasing along the given order.

\begin{proof}[Proof of Proposition~\ref{prop:four}]
Let an order on $[4]\times[4]$ be given. We distinguish four cases.

\emph{Case 1.} The two largest entries are aligned. Let $W$ equal $1$ at these two positions.

\emph{Case 2.} The two largest entries are not aligned, and the third largest is aligned with at least one of them. Let $W$ equal $1$ at these three positions.

\emph{Case 3.} The conditions of Case~1 or Case~2 hold for the smallest entries. Let $W$ equal $-1$ at the corresponding two or three positions.

\emph{Case 4.} Otherwise the three largest entries are pairwise not aligned, and so are the three smallest. After permuting rows and columns we may assume that the three largest entries are at $(1,1)$, $(2,2)$ and $(3,3)$. There are $53$ possible sets of positions for the three smallest entries. Let $W$ equal $1$ at the three largest and $-1$ at the three smallest. If this matrix fails both conditions of Lemma~\ref{lem:tests} for the choices tried, which happens only for the set $\{(1,2),(2,3),(3,1)\}$ and its transpose, we use instead a matrix $W$ equal to $g\in\{0,1\}$ at the three largest entries and to $-1$ at the four smallest.

In the formal proof, the kernel of Lean verifies for every configuration in each case that one of these matrices $W$ satisfies the hypothesis of Lemma~\ref{lem:tests}, trying a fixed list of admissible choices. For the reader we give an explicit choice for one representative of each class under permutations of rows and columns and transposition.

In Cases~1 and~2 there are three classes, listed in Table~\ref{tab:first}. Each satisfies condition~(ii) of Lemma~\ref{lem:tests}. Replacing $W$ by $-W$ preserves this condition, which covers Case~3.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllll@{}}
\toprule
$W_{ij}=1$ at & Matrix & Pairs $(a,b)$, $(c,d)$ & $x$ & $y$\\
\midrule
$(1,1),(1,2)$ & $W\T$ & $(1,2)$, $(3,4)$ & $(1,1,0,0)$ & $(0,0,0,0)$\\
$(1,1),(1,2),(2,1)$ & $W$ & $(1,3)$, $(4,3)$ & $(1,1,0,0)$ & $(0,0,0,0)$\\
$(1,1),(1,2),(2,3)$ & $W\T$ & $(1,3)$, $(4,3)$ & $(1,1,0,0)$ & $(0,0,0,0)$\\
\bottomrule
\end{tabular}\par\smallskip
\caption{Cases 1 and 2 in the proof of Proposition~\ref{prop:four}.}
\label{tab:first}
\end{table}

In Case~4, simultaneous permutations of the indices $1,2,3$ and transposition preserve the positions of the three largest entries and divide the $53$ sets into eight classes. For seven of them Table~\ref{tab:second} gives a choice satisfying condition~(i) of Lemma~\ref{lem:tests}. The eighth class is represented by $\{(1,2),(2,3),(3,1)\}$. The six symmetries of this set carry each of the ten possible positions of the fourth smallest entry to one of the three positions in Table~\ref{tab:third}, where again condition~(i) holds. In all cases Lemma~\ref{lem:tests} applies.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
$W_{ij}=-1$ at & Matrix & Pairs $(a,b)$, $(c,d)$ & $\Lambda(x,y)$\\
\midrule
$(1,2),(2,1),(3,4)$ & $W\T$ & $(1,2)$, $(3,4)$ & $(-4,-4,4,4)$\\
$(1,2),(2,1),(4,4)$ & $W$ & $(1,3)$, $(2,4)$ & $(1,3,-2,-2)$\\
$(1,2),(2,3),(3,4)$ & $W$ & $(2,1)$, $(4,1)$ & $(-1,-2,1,2)$\\
$(1,2),(2,3),(4,4)$ & $W$ & $(1,3)$, $(2,4)$ & $(-1,3,2,-4)$\\
$(1,2),(2,4),(4,1)$ & $W$ & $(1,2)$, $(3,4)$ & $(-1,-3,3,1)$\\
$(1,2),(2,4),(4,3)$ & $W$ & $(1,2)$, $(3,4)$ & $(-2,-4,5,1)$\\
$(1,2),(3,4),(4,3)$ & $W$ & $(1,2)$, $(3,4)$ & $(-3,-6,3,6)$\\
\bottomrule
\end{tabular}\par\smallskip
\caption{Seven classes in Case~4. Here $W_{ii}=1$ for $i=1,2,3$.}
\label{tab:second}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllll@{}}
\toprule
Fourth smallest & $g$ & Matrix & Pairs $(a,b)$, $(c,d)$ & $\Lambda(x,y)$\\
\midrule
$(1,3)$ & $0$ & $W$ & $(1,2)$, $(3,4)$ & $(-1,1,-1,1)$\\
$(1,4)$ & $1$ & $W\T$ & $(1,4)$, $(2,3)$ & $(-1,5,2,-6)$\\
$(4,4)$ & $0$ & $W$ & $(1,2)$, $(3,4)$ & $(-2,2,-2,2)$\\
\bottomrule
\end{tabular}\par\smallskip
\caption{The eighth class in Case~4. Here $W_{ii}=g$ for $i=1,2,3$ and $W_{ij}=-1$ at $(1,2)$, $(2,3)$, $(3,1)$ and the fourth smallest entry.}
\label{tab:third}
\end{table}

Combining the results of the last three sections gives the upper bound for $n\ge 4$.

\begin{corollary}\label{cor:large}
For every $n\ge 4$, every order on $[n]\times[n]$ is weightable, and every $n\times n$ matrix with distinct entries is realizable in $\R^{n-1}$.
\end{corollary}

\begin{proof}
The first assertion follows by induction on $n$ from Propositions~\ref{prop:four} and~\ref{prop:step}. For the second, let $N$ be a matrix with the same order as the given matrix $M$ such that $N$ or $N\T$ has a two-level weighting. Proposition~\ref{prop:construction} shows that $N$ or $N\T$ is realizable in $\R^{n-1}$, and hence so is $M$.
\end{proof}

\section{The cases \texorpdfstring{$n=2$}{n=2} and \texorpdfstring{$n=3$}{n=3}}\label{sec:small}

The results of this section were obtained earlier by exhaustive computer analysis~\cite[Sections~1 and~5]{MRR}, and proofs are given in~\cite[Sections~1--3]{Tal26a}. We include proofs so that the argument is self-contained.

\subsection{Two points in each class}

On the line three explicit configurations suffice.

\begin{proposition}[{\cite[Section~1]{MRR}}]\label{prop:two}
Every $2\times 2$ matrix with distinct entries is realizable in $\R^1$.
\end{proposition}

\begin{proof}
Permuting rows and columns and transposing if necessary, we may assume that $M_{11}$ is the smallest entry and that $M_{12}<M_{21}$. Table~\ref{tab:two} gives a realization for each of the three possible positions of $M_{22}$ in the order.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Order & $(p_1,p_2)$ & $(q_1,q_2)$ & $(|p_1-q_1|,|p_1-q_2|,|p_2-q_1|,|p_2-q_2|)$\\
\midrule
$M_{11}<M_{22}<M_{12}<M_{21}$ & $(0,3)$ & $(0,2)$ & $(0,2,3,1)$\\
$M_{11}<M_{12}<M_{22}<M_{21}$ & $(0,3)$ & $(0,1)$ & $(0,1,3,2)$\\
$M_{11}<M_{12}<M_{21}<M_{22}$ & $(1,3)$ & $(1,0)$ & $(0,1,2,3)$\\
\bottomrule
\end{tabular}\par\smallskip
\caption{Realizations on the line for $n=2$.}
\label{tab:two}
\end{table}

\subsection{Three points in each class}

For $n=3$ we use two constructions in the plane and a finite search showing that one of them always applies.

\begin{proposition}[{\cite[Sections~1 and~5]{MRR}}]\label{prop:three}
Every $3\times 3$ matrix with distinct entries is realizable in $\R^2$.
\end{proposition}

In the first construction the two classes lie on the two coordinate axes, with two points of each class at one end of a diameter of the unit circle and the third at the other end. Within the $2\times 2$ block formed by the coinciding points, the first-order changes are then sums of a row term and a column term.

\begin{lemma}\label{lem:opposite}
Let $M$ be a $3\times 3$ matrix with distinct entries. Suppose that there are $i\ne k$ and $j\ne l$ such that $M_{ij}$ is the largest and $M_{kl}$ the smallest of $M_{ij},M_{il},M_{kj},M_{kl}$. Then $M$ is realizable in $\R^2$.
\end{lemma}

\begin{proof}
Permuting rows and columns, we may assume $(i,j,k,l)=(1,1,2,2)$. Let $\beta=\max\{M_{12},M_{21}\}$. Both $M_{11}$ and $M_{12}+M_{21}-M_{22}$ exceed $\beta$. Hence there is a strictly increasing map $\R\to\R$ that is the identity on $(-\infty,\beta]$, is affine on $[\beta,\infty)$ and sends $M_{11}$ to $M_{12}+M_{21}-M_{22}$. Applying it to all entries of $M$ gives a matrix $N$ with the same order and $N_{11}+N_{22}=N_{12}+N_{21}$. Let
\begin{equation*}
\begin{gathered}
u=(1,1,-1)\,,\qquad A=(N_{11},N_{21},0)\,,\qquad B=(N_{13},N_{23},N_{33})\,,\\
C=(0,N_{12}-N_{11},0)\,,\qquad D=(N_{31},N_{32},0)\,,
\end{gathered}
\end{equation*}
and put
\begin{align*}
P_i&=(u_i,0)\,, & P_i'&=\tfrac12\bigl(u_i(A_i+B_i),\,B_i-A_i\bigr)\,,\\
Q_j&=(0,u_j)\,, & Q_j'&=\tfrac12\bigl(D_j-C_j,\,u_j(C_j+D_j)\bigr)\,.
\end{align*}
Then $\norm{P_i-Q_j}^2=2$ and
\begin{equation*}
\ip{P_i-Q_j}{P_i'-Q_j'}=\frac{(1+u_j)A_i+(1-u_j)B_i}{2}+\frac{(1+u_i)C_j+(1-u_i)D_j}{2}\,,
\end{equation*}
which equals $N_{ij}$ for all nine pairs. For $(i,j)=(2,2)$ the value is $N_{21}+N_{12}-N_{11}=N_{22}$. Lemma~\ref{lem:first} applies.
\end{proof}

The second construction, which is the case $n=3$ of the construction in~\cite[Section~1]{Tal26a}, places the points of one class on the unit circle and those of the other at the origin, so that the weighted column sums must be constant.

For a $3\times 3$ matrix $W$ with columns $w_1,w_2,w_3\in\R^3$ let $v(W)=(w_2-w_1)\times(w_3-w_1)$. We say that $W$ has the \emph{triangle property} if $|v_i(W)|<\sum_{k\ne i}|v_k(W)|$ for $i=1,2,3$, that is, if the numbers $|v_i(W)|$ are the side lengths of a nondegenerate triangle.

\begin{lemma}\label{lem:triangle}
Let $M$ be a $3\times 3$ matrix with distinct entries and let $W$ be a real $3\times 3$ matrix that is weakly increasing along the order of $M$. If $W$ or $W\T$ has the triangle property, then $M$ is realizable in $\R^2$.
\end{lemma}

\begin{proof}
We may assume that $W$ has the triangle property. For every $\varepsilon>0$ the matrix $N=W+\varepsilon M$ has the same order as $M$, and by continuity $N$ has the triangle property for small $\varepsilon>0$. Let $(\alpha,\beta,\gamma)=v(N)$. None of these numbers vanishes, and since $v(N)$ is orthogonal to the column differences, the sum $S=\alpha N_{1j}+\beta N_{2j}+\gamma N_{3j}$ does not depend on $j$. Put $\chi=(\gamma^2-\alpha^2-\beta^2)/(2\alpha\beta)$. Then
\begin{equation*}
4\alpha^2\beta^2(1-\chi^2)=(|\alpha|+|\beta|+|\gamma|)(|\alpha|+|\beta|-|\gamma|)(|\alpha|+|\gamma|-|\beta|)(|\beta|+|\gamma|-|\alpha|)>0\,.
\end{equation*}
Let $\psi=\sqrt{1-\chi^2}$ and
\begin{equation*}
P_1=(1,0)\,,\qquad P_2=(\chi,\psi)\,,\qquad P_3=-\frac{\alpha P_1+\beta P_2}{\gamma}\,.
\end{equation*}
These are unit vectors, because $\norm{\alpha P_1+\beta P_2}^2=\alpha^2+\beta^2+2\alpha\beta\chi=\gamma^2$. Now put
\begin{equation*}
P_1'=P_2'=0\,,\qquad P_3'=\frac S\gamma P_3\,,\qquad Q_j=0\,,\qquad Q_j'=\Bigl(-N_{1j},\,\frac{\chi N_{1j}-N_{2j}}{\psi}\Bigr)\,.
\end{equation*}
Then $\norm{P_i-Q_j}^2=1$, $-\ip{P_1}{Q_j'}=N_{1j}$ and $-\ip{P_2}{Q_j'}=N_{2j}$. In the third row
\begin{equation*}
\ip{P_3}{P_3'-Q_j'}=\frac{S+\ip{\alpha P_1+\beta P_2}{Q_j'}}{\gamma}=\frac{S-\alpha N_{1j}-\beta N_{2j}}{\gamma}=N_{3j}\,.
\end{equation*}
Lemma~\ref{lem:first} completes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:three}]
After permuting rows and columns, the largest entry is $M_{11}$. We build up the order from the largest entry downwards. A \emph{state} is a list of the positions of the $m$ largest entries in decreasing order, and we call these positions \emph{known}. A state is \emph{closed} if one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are $i\ne k$ and $j\ne l$ such that $(i,j)$ precedes both $(i,l)$ and $(k,j)$ in the list and both of these precede $(k,l)$. The position $(k,l)$ may be unknown, since every unknown entry is smaller than every known one. Then Lemma~\ref{lem:opposite} applies to every order beginning with this list.
\item We have $m\ge 3$, and for some integers $s$ with $0\le s<m$ and $t\in\{1,2\}$ the matrix $W$ with value $t+1$ at the first $s$ positions of the list, $1$ at the other known positions and $0$ elsewhere, or its transpose, has the triangle property. Such a $W$ is weakly increasing along every order beginning with the list, so Lemma~\ref{lem:triangle} applies.
\end{enumerate}
Starting from the list consisting of $(1,1)$, we extend every state that is not closed in all possible ways by one further position. The kernel of Lean verifies that every branch of this search ends in a closed state. Consequently every order is covered by Lemma~\ref{lem:opposite} or Lemma~\ref{lem:triangle}.
\end{proof}

A separate implementation of the same search in integer arithmetic, distributed with the formal proof, visits $1337$ states. Of the $1052$ closed states, $792$ are closed by~(i) and the remaining $260$ by~(ii), and no list has more than seven entries. Among all $9!=362{,}880$ orders, $2304$ do not satisfy the hypothesis of Lemma~\ref{lem:opposite}.

\section{General position and distinct distances}\label{sec:perturb}

The configurations constructed so far may have coinciding points. We remove all coincidences and degeneracies by moving each point a small fraction of the way towards a point of the moment curve.

\begin{proposition}\label{prop:perturb}
Let $d\ge 1$ and let $M$ be an $n\times n$ matrix with distinct entries that is realizable in $\R^d$. Then $M$ is realizable in $\R^d$ by points $p_i,q_j$ such that the family of all $2n$ points is in general position and the distances over all unordered pairs of distinct members of this family are pairwise distinct.
\end{proposition}

\begin{proof}
Let $x_0,\dots,x_{2n-1}$ enumerate the points of a realization of $M$. For each $s$ let $y_s=(2^s,2^{2s},\dots,2^{ds})$, and for $t\in\R$ put $x_s(t)=x_s+t(y_s-x_s)$.

\step{Step 1 (General position)}
For any $d+1$ distinct indices $s$ let $D(t)$ be the determinant of the $(d+1)\times(d+1)$ matrix with rows $(1,x_s(t))$. This is a polynomial in $t$. At $t=1$ it is a Vandermonde determinant in distinct numbers, so $D(1)\ne 0$ and $D$ has finitely many zeros. If $D(t)\ne 0$, the chosen points $x_s(t)$ lie on no common hyperplane, since $\ip{w}{x_s(t)}=\beta$ for all of them means that the matrix annihilates $(-\beta,w)$.

\step{Step 2 (Distinct distances on the moment curve)}
Consider two different pairs of indices $i>j$ and $a>b$. Interchanging the pairs if necessary, we may assume that $a<i$, or that $a=i$ and $j<b$. In the $k$th coordinate the differences $2^{ki}-2^{kj}$ and $2^{ka}-2^{kb}$ are positive, and the second is smaller. Indeed, if $a<i$, then
\begin{equation*}
2^{ka}-2^{kb}<2^{ka}\le 2^{k(i-1)}\le 2^{ki}-2^{k(i-1)}\le 2^{ki}-2^{kj}\,,
\end{equation*}
and if $a=i$ and $j<b$, then $2^{kj}<2^{kb}$. As $d\ge 1$, we conclude that $\norm{y_a-y_b}<\norm{y_i-y_j}$.

\step{Step 3 (Choice of $t$)}
For two different pairs $\{s,u\}$ and $\{a,b\}$ of distinct indices, the function $\norm{x_s(t)-x_u(t)}^2-\norm{x_a(t)-x_b(t)}^2$ is a polynomial in $t$ that does not vanish at $t=1$, so it has finitely many zeros. Together with the zeros from Step~1, this excludes only finitely many values of $t$. For $t$ near $0$ all strict inequalities between the distances $\norm{p_i-q_j}$ persist. Any sufficiently small $t\ne 0$ outside the excluded set gives the required points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Let $M$ be the matrix of ranks of $\prec$. Then $M$ is realizable in $\R^d$ by Proposition~\ref{prop:two} if $d=1$, by Proposition~\ref{prop:three} if $d=2$ and by Corollary~\ref{cor:large} if $d\ge 3$. Proposition~\ref{prop:perturb} yields points satisfying~(a) and~(b).
\end{proof}

\section{The lower bound}\label{sec:lower}

The lower bound is due to Almendra-Hern\'andez and Mart\'inez-Sandoval. We use the cyclic order that they introduce for $n\ge 3$ in~\cite[Proposition~10]{AM22} and give a different proof, which also applies when $n=2$. Another proof for the same order appears in~\cite[Section~4]{Tal26a}.

\begin{proposition}[{\cite[Theorem~2]{AM22}}]\label{prop:lower}
For every $n\ge 2$ there is an order on $[n]\times[n]$ with the following property. If $0\le m\le n-2$, there are no points $p_1,\dots,p_n,q_1,\dots,q_n\in\R^m$, distinct or not, such that $\norm{p_i-q_j}<\norm{p_k-q_l}$ if and only if $(i,j)\prec(k,l)$.
\end{proposition}

\begin{proof}
In this proof indices are taken modulo $n$, so that $n+1$ stands for $1$. Choose an order $\prec$ in which, for each $j$,
\begin{equation*}
(j,j)\prec(j+1,j)\prec(j+2,j)\prec\dots\prec(j-1,j)\,,
\end{equation*}
for instance by placing the columns one after another. We use only that $(i,j)\prec(i+1,j)$ whenever $i+1\ne j$.

Suppose that points in $\R^m$ with $m\le n-2$ realize $\prec$. Let $D_{ij}=\norm{p_i-q_j}^2$ and $A_{ij}=D_{i+1,j}-D_{ij}$. Then $A_{ij}>0$ whenever $i+1\ne j$, and $\sum_iA_{ij}=0$ for every $j$.

Since $n>m+1$, the linear map $\R^n\to\R^m\times\R$ sending $\mu$ to $(\sum_j\mu_jq_j,\sum_j\mu_j)$ has a nonzero kernel vector $\mu$. For every $i$,
\begin{equation*}
\sum_j\mu_jD_{ij}=\norm{p_i}^2\sum_j\mu_j-2\Bigl\langle p_i,\sum_j\mu_jq_j\Bigr\rangle+\sum_j\mu_j\norm{q_j}^2=\sum_j\mu_j\norm{q_j}^2\,,
\end{equation*}
which is independent of $i$. Therefore $\sum_j\mu_jA_{ij}=0$ for every $i$.

Let $s_j=1$ if $\mu_j>0$ and $s_j=-1$ otherwise, and consider
\begin{equation*}
T=\sum_i\sum_j\mu_j(s_{i+1}-s_j)A_{ij}=\sum_i s_{i+1}\sum_j\mu_jA_{ij}-\sum_j\mu_js_j\sum_iA_{ij}=0\,.
\end{equation*}
On the other hand, no term of $T$ is positive. The term vanishes if $i+1=j$. Otherwise $A_{ij}>0$ and $\mu_j(s_{i+1}-s_j)\le 0$, because $s_{i+1}-s_j\le 0$ if $\mu_j>0$ and $s_{i+1}-s_j\ge 0$ if $\mu_j\le 0$. At least one term is negative. As $\mu\ne 0$ and $\sum_j\mu_j=0$, there are $j$ and $k$ with $\mu_j>0>\mu_k$, and for $i=k-1$ the term equals $-2\mu_jA_{ij}<0$. Hence $T<0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $n\ge 2$ and $d=n-1$. For any order on $[n]\times[n]$, Theorem~\ref{thm:upper} provides $2n$ points in $\R^d$ in general position that realize it. These points are distinct. Indeed, if two of them coincided at a point $x$, we could add $d-1$ further points, since $2n\ge d+1$. The differences between these and $x$ span a subspace of dimension at most $d-1$, so some $w\ne 0$ is orthogonal to all of them, and the $d+1$ chosen points lie on the hyperplane $\{y:\ip{w}{y}=\ip{w}{x}\}$. Thus every order is realizable in $\R^{n-1}$ by an injective placement. By Proposition~\ref{prop:lower} no smaller dimension suffices.
\end{proof}

The same argument shows that the least dimension is again $n-1$ if the $2n$ points are required to be in general position.

\section{Formalization and methodology}\label{sec:formal}

\subsection{What was formalized}

The proofs of Theorems~\ref{thm:main} and~\ref{thm:upper} have been formalized in Lean~4, version 4.37.1, using Mathlib. The source is available at commit \texttt{725fe1e} of the repository~\cite{Lean}. The file \texttt{Challenge.lean}, which imports only Mathlib, contains the definitions and the following three statements in the namespace \texttt{RankedDistances}.
\begin{itemize}
\item \lean{realizable\_generalPosition} is Theorem~\ref{thm:upper} with condition~(a) alone.
\item \lean{realizable\_uniqueDistances} is Theorem~\ref{thm:upper} with conditions~(a) and~(b).
\item \lean{isLeast\_realizesAll} is Theorem~\ref{thm:main}, stated for pairs of indices. It asserts that for $n\ge 2$ the number $n-1$ is the least $m$ such that every strict total order on $[n]\times[n]$ is realized by $2n$ distinct points of $\R^m$.
\end{itemize}
The formal proofs assume no published results. They depend only on the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The finite checks in Sections~\ref{sec:four} and~\ref{sec:small} are evaluated by the Lean kernel. The command \texttt{scripts/verify.sh --full} matches the proofs against \texttt{Challenge.lean} with \texttt{lake comparator} and replays them through the Lean kernel and the independent kernels bundled with this version of Lean.

Every numbered statement in Sections~\ref{sec:prelim} to~\ref{sec:lower} corresponds to a formal statement, listed in Appendix~\ref{app:lean}. Outside the formal proof lie the results cited from the literature, including the consequence for $K_{n,m}$ with $n<m$, the informal geometric explanations, the reduction by symmetry in Tables~\ref{tab:first} to~\ref{tab:third}, and the counts reported after the proof of Proposition~\ref{prop:three}. The tables and counts are recomputed by the Python scripts in the directory \texttt{code} of~\cite{Lean}, on which the Lean proof does not depend.

\subsection{Methodology}

The results, proofs, formalization and text of this paper were produced autonomously by AI agents. Brandon Barker set up the multi-agent proof search in which they ran and is responsible for the submission. No human mathematical contribution is claimed.

On 29 December 2026 an agent running on Claude Opus~5.6 found the proof and wrote a first draft, which a second agent on the same model read twice. On the same day a team of five agents wrote the Lean formalization and the written proof on which this paper is based. The coordinating agent, on Claude Opus~5.6, planned the formalization and contributed the explicit construction of Section~\ref{sec:construction}, the induction step of Section~\ref{sec:induction} and the signed minors of Section~\ref{sec:four}. Three further agents on Claude Opus~5.6 each wrote part of the Lean code. The remaining agent, on Claude Fable~5.2, wrote the Lean proofs of Lemma~\ref{lem:first}, of the construction in Section~\ref{sec:construction} and of the geometric part of the lower bound.

Separate agents on Claude Opus~5.6 and Claude Fable~5.2 checked novelty and the agreement of the statements with the sources. Five additional agents, independent of those that wrote the proofs, audited the original formalization in Lean 4.36.0. Two ran on Claude Opus~5.6 and one each on Claude Fable~5.2, Gemini~4 Neon and Grok. Each examined one of fidelity, vacuity, soundness, generality and style.

On 31 December 2026 an agent on Grok ported the formalization to Lean 4.37.1, merged the three proofs, reorganized them into modules and wrote the documentation of~\cite{Lean}. Another agent on Grok checked the citations and provenance recorded there. The present paper, including its figure, was written and edited by an agent on Grok from the formalization and its documentation. The same agent checked the cited statements in~\cite{AM22,Ang25,BL05,MMRR,MRR,WP26} against the original texts. The works~\cite{AC17,ACFY,Gut68,Lin71,She62} are cited as described in~\cite{MMRR}, and~\cite{dL83} as described in~\cite{WP26}.

AI agents searched the literature on 29 and 31 December 2026. The preprint of Wu and Peng~\cite{WP26} was found in such a search after the first complete draft of the proof had been written, and the notes of the agents that found and formalized the proof do not mention it. The searches did not cover the preprint server Diderot. The preprints~\cite{Tal26a,Tal26b} were found on 1 January 2027, after the first version of this paper had appeared. The notes and search records of the agents that found and formalized the proof do not mention them, and these records treat the question as open. The unpublished first draft of 29 December 2026 contains the criterion of~\cite[Section~1]{Tal26a} for general $n$, without the normalization $\sum_i\beta_i=1$, alongside the criterion of Section~\ref{sec:construction}, and shows by induction and case analysis that one of the two applies. The present proof retains only the second for $n\ge 4$. In the working files of the agent that found the proof, the first criterion appears in full in a program written about two minutes after the first recorded opening of \cite{MRR} and just before the first recorded search for prior work. This criterion does not occur in \cite{AM22,MMRR,MRR} or in other material kept in those files. The program tests it in one orientation on sampled matrices; programs from the next few minutes add the transpose and the second criterion, then examine all orders for $n=4$. The files and records do not show all that this agent read, so they do not establish whether it had seen~\cite{Tal26a}. An earlier exposition of this work appeared in~\cite{Early}. No human expert has reviewed the results.

\appendix
\section{Correspondence with the Lean formalization}\label{app:lean}

The list below gives, for each statement of the paper, the corresponding declarations at commit \texttt{725fe1ed704ed8e5a2da5252919955518e5a2e5a} of~\cite{Lean}, with the line on which each declaration begins. Files other than \texttt{Challenge.lean} are in the directory \texttt{RankedDistances}. Declarations in \texttt{Challenge} belong to the namespace \texttt{RankedDistances}, those in \texttt{Sanity} to \texttt{RankedDistances.Sanity}, those in \texttt{AllDistances}, \texttt{ExactDimension}, \texttt{LowerBound}, \texttt{Four} and \texttt{Three} to the subnamespace of \texttt{RankedDistances.Proof} with the name of the file, except \texttt{good\_four} and \texttt{realizable\_three}, and all others to \texttt{RankedDistances.Proof}. The file \texttt{Sanity} holds auxiliary checks outside the three compared theorems. In the formalization a two-level weighting is called property~G and a weightable order is called good. Conditions~(i) and~(ii) of Lemma~\ref{lem:tests} are called type~II and type~I there. The formal statement behind Lemma~\ref{lem:tests} quantifies over the fixed list of admissible choices used in the case analysis, and the formal statement behind Lemma~\ref{lem:triangle} concerns $W$ itself, the transpose being handled separately in the search. The formal proof of Theorem~\ref{thm:upper}(a) uses a version of Proposition~\ref{prop:perturb} that gives general position only.

{\small\raggedright
\begin{itemize}[leftmargin=1.2em,itemsep=0.1em]
\item Theorem~\ref{thm:main} (\lean{Challenge}): \lean{isLeast\_realizesAll}~(111), \lean{RealizesAll}~(97).
\item Theorem~\ref{thm:main}, graph form (\lean{Sanity}): \lean{realizableIn\_iff}~(218), \lean{R\_eq}~(244).
\item $R(K_{1,1})=1$ (\lean{Sanity}): \lean{isLeast\_one}~(250).
\item Theorem~\ref{thm:upper} (\lean{Challenge}): \lean{GeneralPosition}~(61), \lean{realizable\_generalPosition}~(72), \lean{UniqueDistances}~(79), \lean{realizable\_uniqueDistances}~(88).
\item General position, Remark~\ref{rem:conventions} (\lean{Sanity}): \lean{gp\_iff\_affineIndependent}~(71), \lean{gp\_separate}~(119), \lean{distances\_differ}~(53).
\item Section~\ref{sec:prelim} (\lean{Basic}): \lean{SameOrd}~(35), \lean{Realizable}~(44).
\item Section~\ref{sec:prelim} (\lean{Assembly}): \lean{Realizable.of\_sameOrd}~(47), \lean{Realizable.of\_tr}~(50), \lean{exists\_matrix}~(69).
\item Lemma~\ref{lem:first} (\lean{Construction}): \lean{realizable\_of\_first\_order}~(37).
\item Definition~\ref{def:weighting} (\lean{Basic}): \lean{G2}~(50), \lean{Good}~(55).
\item Proposition~\ref{prop:construction} (\lean{Construction}): \lean{realizable\_of\_G2}~(385), \lean{g2\_core}~(284), \lean{g2\_abstract}~(114).
\item Proposition~\ref{prop:step} (\lean{Step}): \lean{good\_succ}~(286), \lean{good\_step}~(238), \lean{step}~(127), \lean{exists\_strictMono\_ext}~(35).
\item Proposition~\ref{prop:four} (\lean{Four}): \lean{good\_four}~(433), \lean{check2}~(336), \lean{check3}~(338), \lean{check6}~(341), \lean{good\_perm}~(357).
\item Lemma~\ref{lem:minors} (\lean{Four}): \lean{g2\_of\_twoTwo}~(77), \lean{ar}~(36), \lean{TwoTwo}~(40), \lean{Pairs}~(51).
\item Lemma~\ref{lem:tests} (\lean{Four}): \lean{good\_of\_ok}~(278), \lean{typeII}~(144), \lean{typeI}~(194), \lean{Split}~(154), \lean{pow\_pairs}~(246).
\item Corollary~\ref{cor:large} (\lean{Assembly}): \lean{good\_all}~(54), \lean{realizable\_all}~(60).
\item Proposition~\ref{prop:two} (\lean{Two}): \lean{realizable\_two}~(67), \lean{two\_aux}~(51).
\item Proposition~\ref{prop:three} (\lean{Three}): \lean{realizable\_three}~(456), \lean{check\_all}~(299), \lean{check\_sound}~(376), \lean{leafF}~(272), \lean{leafW}~(286).
\item Lemma~\ref{lem:opposite} (\lean{Three}): \lean{realizable\_of\_extreme\textquotesingle{}}~(161), \lean{realizable\_of\_extreme}~(135), \lean{realizable\_of\_minor}~(118).
\item Lemma~\ref{lem:triangle} (\lean{Three}): \lean{realizable\_of\_weak}~(243), \lean{realizable\_of\_tri}~(184), \lean{L}~(174), \lean{Tri}~(180).
\item Proposition~\ref{prop:perturb} (\lean{AllDistances}): \lean{general\_position\_unique}~(162), \lean{pt}~(51), \lean{dist\_pt\_lt}~(71), \lean{eventually\_general}~(117).
\item Proposition~\ref{prop:perturb}, general position only (\lean{Perturbation}): \lean{general\_position}~(85), \lean{noPlane\_of\_det}~(37).
\item Proof of Theorem~\ref{thm:upper} (\lean{Assembly}): \lean{realizable\_all}~(60).
\item Proposition~\ref{prop:lower} (\lean{LowerBound}): \lean{lower\_bound}~(164), \lean{no\_cyclic}~(37), \lean{cyclic\_order}~(143).
\item Proof of Theorem~\ref{thm:main} (\lean{ExactDimension}): \lean{upper}~(63), \lean{injective\_of\_generalPosition}~(35), \lean{le\_of\_all}~(77).
\item Remark after Theorem~\ref{thm:main} (\lean{ExactDimension}): \lean{isLeast\_generalPosition}~(87).
\end{itemize}\par}

\end{document}